\documentclass[11pt,a4paper,leqno]{amsart}
\usepackage[a4paper,textwidth=6.32in,textheight=9.65in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{color}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Realizing cyclotomic denominators in skew q-hook formulas},
  pdfauthor={QIANYI YE, JIAYI GUO},pdfkeywords={skew shapes, excited diagrams, hook lengths, cyclotomic polynomials, Laurent series}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{f_q^{\lambda/\mu}}
\newcommand{\NN}{\Z_{\ge 0}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\den}{den}
\DeclareMathOperator{\core}{core}

\newcommand{\hooks}[2]{%
  \begingroup
  \setlength{\unitlength}{1.32em}%
  \begin{picture}(6,3)
    {\color[gray]{.80}\put#1{\rule{\unitlength}{\unitlength}}%
                      \put#2{\rule{\unitlength}{\unitlength}}}%
    \linethickness{.35pt}%
    \multiput(0,0)(1,0){2}{\line(0,1){3}}%
    \multiput(2,1)(1,0){4}{\line(0,1){2}}%
    \put(6,2){\line(0,1){1}}%
    \put(0,0){\line(1,0){1}}\put(0,1){\line(1,0){5}}%
    \multiput(0,2)(0,1){2}{\line(1,0){6}}%
    \small
    \put(0,2){\makebox(1,1){8}}\put(1,2){\makebox(1,1){6}}%
    \put(2,2){\makebox(1,1){5}}\put(3,2){\makebox(1,1){4}}%
    \put(4,2){\makebox(1,1){3}}\put(5,2){\makebox(1,1){1}}%
    \put(0,1){\makebox(1,1){6}}\put(1,1){\makebox(1,1){4}}%
    \put(2,1){\makebox(1,1){3}}\put(3,1){\makebox(1,1){2}}%
    \put(4,1){\makebox(1,1){1}}\put(0,0){\makebox(1,1){1}}%
  \end{picture}%
  \endgroup}

\newcommand{\gauss}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!q}}
\title[Cyclotomic denominators of skew $q$-hook formulas]{Realizing cyclotomic denominators\\
in skew $q$-hook formulas}
\author{QIANYI YE, JIAYI GUO}
\date{}

\begin{document}

\begin{abstract}
For every odd prime $p$, we realize the cyclotomic polynomial $\Phi_{2p}$
as the entire reduced denominator of each of the two skew $q$-hook
formulas of Kirillov and Scrimshaw. For the connected shape
$(a,p+2,1^{p-2})/(2)$, with $a\geq p+2$, this occurs precisely when
$2p$ divides $a$, with parameter $2p-1$ in the hook-content formula.
We prove that both reduced numerators then have nonnegative integer
coefficients by splitting the hook sum into two quotients involving
Gaussian binomial coefficients. Two inner cells are necessary. In fact,
we determine both denominators for a one-cell inner partition in terms
of cores and diagonal hooks. The positive rationality conjectures hold
as stated, but the denominators above rule out the additional requirement
of coprimality. We also compute the leading Laurent term at $q=-1$
for arbitrary skew shapes.
\end{abstract}

\maketitle

\section{Introduction}

Kirillov and Scrimshaw \cite{KS} asked for positive rational
presentations of two skew $q$-hook formulas with a sign condition at
$-1$. Clearing hook factors gives such presentations. Can cancellation
leave a single cyclotomic polynomial with a negative coefficient as
the entire denominator? How small can the inner partition be?

Let $\mu\subseteq\lambda$ be partitions and $n=|\lambda/\mu|$.
In English notation, a cell $u=(i,j)$ in row $i$ and column $j$ of
$\lambda$ has content $c(u)=j-i$ and hook length
$h(u)=\lambda_i-j+\lambda'_j-i+1$, where $\lambda'$ is the conjugate
partition. All hooks are taken in $\lambda$.

For $D\subseteq\lambda$, an \emph{excited move} replaces $(i,j)\in D$ by
$(i+1,j+1)$ if $(i+1,j)$, $(i,j+1)$ and $(i+1,j+1)$ belong to
$\lambda\setminus D$. Let $\E=\E(\lambda/\mu)$ be the set of
\emph{excited diagrams} obtained from $\mu$ by such moves, including
$\mu$ itself. Each diagram occurs once.

Write $[d]=1+q+\cdots+q^{d-1}$ for $d\geq1$ and $[n]!=[1]\cdots[n]$.
Empty products are $1$. For $X=\lambda/\mu$ and an integer $r$ at least
the number $\ell(\lambda)$ of rows, Kirillov and Scrimshaw \cite{KS} define
\begin{align}
 f_X&=\F=[n]!\sum_{D\in\E}\prod_{u\in\lambda\setminus D}
                    \frac1{[h(u)]},\label{eq:f}\\
 g_{X,r}&=\frac{H_{\lambda/\mu}(r;q)}{[n]!}
  =\sum_{D\in\E}\prod_{u\in\lambda\setminus D}
                    \frac{[r+c(u)]}{[h(u)]}.\label{eq:g}
\end{align}
At $q=1$, \eqref{eq:f} counts standard Young tableaux by Naruse's
formula \cite{MPP1,N}, and \eqref{eq:g} counts semistandard $r$-content
tableaux \cite{CK}. Inserting $q^{\lambda'_j-i}$ for each
$(i,j)\in\lambda\setminus D$ in \eqref{eq:f} gives the major
index polynomial of Morales, Pak and Panova \cite{MPP1}.

Excited moves preserve content. This gives the identity \cite[Theorem~3.1]{KS}
\begin{equation}\label{eq:transfer}
 g_{X,r}=\frac{\prod_{u\in X}[r+c(u)]}{[n]!}\,f_X .
\end{equation}

Write $\den R$ for the monic denominator of $R$ in lowest terms
over $\Q[q]$, and $\Phi_d$ for the $d$th cyclotomic polynomial.
For $Z=(2,2)/(1)$ the two excited diagrams remove hooks $3$ and $1$,
giving $f_Z=([3]+1)/[2]$ and $\den f_Z=\Phi_2$.
Our main result gives denominators with alternating signs.

\newpage
\begin{theorem}\label{thm:family}
Let $p$ be an odd prime and $a\geq p+2$ an integer. The skew shape
$X_{p,a}=(a,p+2,1^{p-2})/(2)$ is connected, and
\[
 \den f_{X_{p,a}}=\Phi_{2p}
 \quad\Longleftrightarrow\quad 2p\mid a
 \quad\Longleftrightarrow\quad
 \den g_{X_{p,a},\,2p-1}=\Phi_{2p}.
\]
When $2p\mid a$, both reduced numerators belong to $\NN[q]$.
\end{theorem}

Taking $a=2p$ gives one shape for each of infinitely many distinct
denominators. For instance, $(6,5,1)/(2)$ gives $\Phi_6=1-q+q^2$
and $(10,7,1,1,1)/(2)$ gives $\Phi_{10}=1-q+q^2-q^3+q^4$.
The proof separates two questions.
Evaluation at a primitive $2p$th root detects the pole. To exclude all
other poles, we split the sum over three excited diagrams into two
quotients and use Gaussian unimodality to prove coefficientwise
nonnegativity after division.

A single inner cell imposes a restriction on the orders of the poles.
\begin{theorem}\label{thm:one}
Let $X=\lambda/(1)$, $N=|\lambda|$ and
$\delta=\gcd\{h(i,i):(i,i)\in\lambda\}$. Then
\begin{equation}\label{eq:den}
 \den f_X=\prod_{\substack{d\mid N,\ d>1\\
             \core_d(\lambda)=\varnothing,\ d\nmid\delta}}\Phi_d(q),
 \qquad
 \den g_{X,r}=\gcd\bigl(\den f_X,[r]\bigr).
\end{equation}
If $\Phi_d$ divides either denominator, then $\Phi_e$ divides
that same denominator for some prime power $e>1$ dividing $d$.
\end{theorem}

Here $\core_d(\lambda)$ is the partition left after removing rim hooks
of length $d$ as long as possible. The gcd in \eqref{eq:den} is monic.

Thus \eqref{eq:den} decides polynomiality for these shapes.
Coefficientwise nonnegativity requires a separate argument.

\begin{corollary}\label{cor:min}
Let $X=\lambda/\mu$. If $\den f_X$ or $\den g_{X,r}$ equals
$\Phi_d$ for some $d>1$ that is not a prime power, then $|\mu|\geq2$.
For every odd prime $p$, equality is attained for $d=2p$
simultaneously for both functions on infinitely many connected shapes.
\end{corollary}

\begin{proof}
For $\mu=\varnothing$ both functions are polynomials by the straight
$q$-hook and hook-content formulas \cite{BS,KS}. If $|\mu|=1$,
Theorem~\ref{thm:one} forces a second factor $\Phi_e$ with $1<e<d$.
Theorem~\ref{thm:family} gives equality for every positive multiple
$a$ of $2p$.
\end{proof}

\subsection*{Positive presentations}
We retain the numbering of the conjectures in \cite{KS}.

\begin{conjecture}[Kirillov--Scrimshaw]\label{conj:f}
For every skew shape $X$, there exist $A,B\in\NN[q]$ with $B\ne0$
such that $f_X=A/B$ and $A(-1)\geq0$.
\end{conjecture}

\begin{conjecture}[Kirillov--Scrimshaw]\label{conj:g}
For every skew shape $X$ and integer $r\geq\ell(\lambda)$,
there exist $A,B\in\NN[q]$ with $B\ne0$ such that
$g_{X,r}=A/B$ and $A(-1)\geq0$.
\end{conjecture}

For $Y\subseteq\lambda$ put $P(Y)=\prod_{u\in Y}[h(u)]$. Given a finite
multiset $I$ of positive integers, set
\begin{equation}\label{eq:RI}
 W_I=\prod_{b\in I}[b],\qquad
 R_I=W_I\sum_{D\in\E}\frac1{P(\lambda\setminus D)}
     =\frac{W_I\sum_{D\in\E}P(D)}{P(\lambda)} .
\end{equation}
For analogous sums with cell weights $x_i-y_j$ see \cite[Section~3.1]{MPP3}.
Write $A_I,B$ for the numerator and denominator in the last fraction.
Then $f_X=R_{I_f}$ and $g_{X,r}=R_{I_g}$, where
\[
 I_f=\{1,\ldots,n\},\qquad I_g=\{r+c(u):u\in X\}
\]
with multiplicities. Every entry of $I_g$ is at least $r+1-\ell(\lambda)\geq1$.

\begin{proof}[Proof of Conjectures~\ref{conj:f} and~\ref{conj:g}]
The last equality in \eqref{eq:RI} follows from
$P(D)P(\lambda\setminus D)=P(\lambda)$. Both $A_I$ and $B$
have nonnegative integer coefficients and $B(0)=1$.
At $q=-1$ each $[b]$ is $0$ or $1$, so $A_I(-1)\geq0$.
\end{proof}

Suppose we also require $A$ and $B$ to be coprime in $\Q[q]$.
In the example of Billey and Swanson \cite[Example~29]{BS}, cancellation
gives $[6]/([2][3])=1-q+q^2$.

Theorem~\ref{thm:family} rules out this strengthening of both conjectures.
For $2p\mid a$, any denominator in lowest terms for either function
in that theorem is a nonzero scalar multiple of
\[
 \Phi_{2p}(q)=\frac{1+q^p}{1+q}=\sum_{j=0}^{p-1}(-q)^j .
\]
Multiplying both reduced polynomials by $[p]$ restores nonnegative
coefficients without a common zero at $-1$, since
$[p]\Phi_{2p}=[2p]/[2]$ and $[p](-1)=1$.

For general skew shapes, Theorems~\ref{thm:order} and~\ref{thm:positive}
give the leading term at $-1$ and allow cancellation of all common
factors $1+q$ in \eqref{eq:RI}. Corollary~\ref{cor:sign} treats signs
in lowest terms. Section~\ref{sec:examples} corrects an example in
\cite{KS} and separates the two polynomiality conditions.

\section{A family with two inner cells}\label{sec:two}

Write $C(m,k)=\gauss{m}{k}=[m]!/([k]![m-k]!)$ for $0\leq k\leq m$.
We use the classical symmetry and unimodality of Gaussian binomial
coefficients \cite[Corollary~4.1]{PP}. We also use the following
criterion of Reiner, Stanton and White \cite[Proposition~10.1(iii)]{RSW}.
If $P\in\NN[q]$ has symmetric unimodal coefficients and $[d]$ divides
$P$, then $P/[d]\in\NN[q]$. Indeed, monic division gives integrality, and symmetry
passes to the quotient. In its first half the coefficients of
$(1-q)P/(1-q^d)$ are sums of nonnegative first differences of $P$.
More generally, for symmetric unimodal $P\in\NN[q]$ and $1\leq m\leq d$,
Guo and Krattenthaler \cite[Lemma~5.1]{GK} show that $[m]P/[d]$
has nonnegative coefficients whenever it is a polynomial.

One factor in our application has gaps in its coefficient sequence.
The parity of the degree of the other factor will be useful.

\begin{lemma}\label{lem:odd}
Suppose that $T\in\NN[q]$ has odd degree and symmetric unimodal
coefficients. For every $m\geq1$, the polynomial
$(1+q^2+\cdots+q^{2m-2})T$ has symmetric unimodal coefficients.
\end{lemma}

\begin{proof}
For $T=\sum_{i=0}^{D}t_iq^i$ and $t_{-1}=0$, symmetry gives
\[
 T=\sum_{i=0}^{\lfloor D/2\rfloor}(t_i-t_{i-1})q^i[D-2i+1].
\]
All multiplicities are nonnegative. This expansion, valid for arbitrary
$D$, shows that products of symmetric unimodal polynomials with
nonnegative coefficients are symmetric unimodal, since a product of
two intervals $[u][v]$ has this property and the centers add.

Here each $D-2i+1$ is even, say $2k$. Writing $[j]_{q^2}$ for $[j]$
with $q$ replaced by $q^2$, we have
\[
 [2k][m]_{q^2}=(1+q)[k]_{q^2}[m]_{q^2}.
\]
This repeats each coefficient of $[k][m]$ twice in succession.
After shifting by $q^i$, all the resulting sequences are symmetric
and unimodal about $D/2+m-1$. Their sum has the same property.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Put $X=X_{p,a}$, $r=2p-1$ and $n=a+2p-2$. The first two skew rows
overlap in columns $3,\ldots,p+2$, and all subsequent pairs of
consecutive rows overlap in column $1$. Thus $X$ is connected.

\emph{The hook products.}
The only possible moves are $(1,2)\to(2,3)$ followed by
$(1,1)\to(2,2)$. No move reaches the third row, which
has length one. As in \cite{JM}, extending the first row leaves
the excited diagrams unchanged.
For $(p,a)=(3,6)$ the three diagrams are shaded below.
\[
 \vcenter{\hbox{\hooks{(0,2)}{(1,2)}}}\quad\longrightarrow\quad
 \vcenter{\hbox{\hooks{(0,2)}{(2,1)}}}\quad\longrightarrow\quad
 \vcenter{\hbox{\hooks{(1,1)}{(2,1)}}}
\]
In general the removed hook pairs are $(a+p-1,a)$, $(a+p-1,p)$
and $(p+1,p)$. Their contribution to \eqref{eq:RI} is
\[
 S=\sum_{D\in\E}P(D)=[a+p-1]([a]+[p])+[p+1][p].
\]
The first row has hook lengths $a+p-1$, then $a,a-1,\ldots,a-p$,
then $a-p-2,\ldots,1$. The last block is empty if $a=p+2$.
The second row contributes $[2p][p+1]!$ and the remaining rows
contribute $[p-2]!$. Cancelling the first row against $[n]!$ gives
\begin{equation}\label{eq:raw}
 f_X=\frac{[a-p-1]S\prod_{j\in J}[a+j]}{[2p][p+1]![p-2]!},
 \qquad J=\{1,\ldots,2p-2\}\setminus\{p-1\}.
\end{equation}
The shifted contents of the first row, second row and remaining rows
are the intervals $[2p+1,n]$, $[2p-2,3p-1]$ and $[p,2p-3]$,
respectively. Together they give $p,\ldots,n$ and a second copy
of $2p+1,\ldots,3p-1$. Thus \eqref{eq:transfer} gives
\begin{equation}\label{eq:mult}
 \frac{g_{X,r}}{f_X}=\prod_{j=1}^{p-1}\frac{[2p+j]}{[j]}
                   =C(3p-1,p-1).
\end{equation}
This multiplier is $1$ at a primitive $2p$th root $z$.
At $-1$ each ratio has limit $1$ for odd $j$ and $(2p+j)/j$
for even $j$, so the multiplier is positive there.

\emph{Necessary congruences.}
For either function to have a pole at $z$, no $a+j$ with $j\in J$
can be divisible by $2p$, since $[2p]$ is the only vanishing factor
in the denominator of \eqref{eq:raw}. This leaves
$a\equiv0,1,p+1\pmod{2p}$. The factor $[a-p-1]$ excludes $p+1$.
If $a$ is odd, then $S(-1)=2$. There are $p-1$ even indices in
$[a-p-1]\prod_{j\in J}[a+j]$ and
$1+(p+1)/2+(p-3)/2=p$ in the denominator.
Every even bracket has a simple zero at $-1$. Hence both functions
have a pole at $-1$ and neither can have denominator $\Phi_{2p}$.
This leaves only $2p\mid a$.

\emph{Survival of the pole.}
Suppose henceforth that $2p\mid a$. Neither $[a-p-1]$ nor any
$[a+j]$ with $j\in J$ vanishes at $z$. Since $z^p=-1$,
\[
 S(z)=[p](z)\bigl([p-1](z)+[p+1](z)\bigr)
     =[p](z)\frac{2+z+z^{-1}}{1-z}\ne0 .
\]
Indeed $2+z+z^{-1}=|1+z|^2>0$. Both functions have a simple
pole at $z$.

\emph{Cancellation of the remaining factors.}
Put
\[
 U=\frac{[a-p-1]}{[2]},\qquad
 T=C(a+2p-2,2p-2)C(2p-2,p-2).
\]
Since $p$ is an odd prime, $[2p]=[2][p]\Phi_{2p}$.
The first summand of $S$ supplies the missing index $p-1$ in $J$.
For the second summand, split $J$ into $1,\ldots,p-2$ and
$p,\ldots,2p-2$. Substituting in \eqref{eq:raw} gives
\begin{equation}\label{eq:split}
 \Phi_{2p} f_X
 =\left(1+\frac{[a]}{[p]}\right)\frac{UT}{[p+1]}
   +U C(a+p-2,p-2)\frac{C(a+2p-2,p-1)}{[p]} .
\end{equation}
The ratios $U$ and $[a]/[p]$ are geometric sums. In
$C(a+2p-2,p-1)$ the numerator indices run from $a+p$ to
$a+2p-2$ and the denominator indices from $1$ to $p-1$.
Since $p$ is prime, $[p]=\Phi_p$ divides $[a+p]$ and is coprime
to every denominator factor. The quotient criterion therefore proves
nonnegativity of the second term in \eqref{eq:split}.

To treat the first term, let $d>1$ divide $p+1$. The multiplicity
of $\Phi_d$ in $C(2p-2,p-2)$ is
\[
 \left\lfloor\frac{2p-2}{d}\right\rfloor
 -\left\lfloor\frac{p-2}{d}\right\rfloor
 -\left\lfloor\frac{p}{d}\right\rfloor .
\]
It is $1$ precisely when the least nonnegative residues of $p-2$
and $p$ sum to at least $d$. These residues are $1,1$ for $d=2$,
$0,2$ for $d=3$, and $d-3,d-1$ for $d\geq4$.
Thus the only possible missing factor of $[p+1]$ is $\Phi_3$.

If $3\mid p+1$ and $3\mid a$, then $3\mid a-p-1$, so $\Phi_3$
divides $U$. If $3\mid p+1$ and $3\nmid a$, then $2p-2\equiv2\pmod3$.
Adding $a$ therefore gives a carry modulo $3$, so $\Phi_3$ divides
$C(a+2p-2,2p-2)$.
As $[p+1]=\prod_{d\mid p+1,\,d>1}\Phi_d$ is squarefree, this proves $[p+1]\mid UT$.

Finally, $T$ has symmetric unimodal coefficients and odd degree
$a(2p-2)+p(p-2)$. Lemma~\ref{lem:odd} with $m=(a-p-1)/2$
shows that $UT$ is symmetric unimodal. The quotient criterion yields
$UT/[p+1]\in\NN[q]$. By \eqref{eq:split} and \eqref{eq:mult},
both $\Phi_{2p} f_X$ and $\Phi_{2p} g_{X,r}$ belong to $\NN[q]$.
The pole at $z$ shows that both fractions are in lowest terms.
\end{proof}

\section{A single inner cell}

Let $F=f_\lambda$ and $G_r=g_{\lambda,r}$ for $|\lambda|=N>0$.
We recall the two straight-shape specializations needed below.

\begin{lemma}\label{lem:core}
Let $z$ be a primitive $d$th root with $d>1$.
If $d\mid N$, then $F(z)\ne0$ precisely when
$\core_d(\lambda)=\varnothing$. If $d\mid r$, then $G_r(z)\ne0$
precisely under the same condition.
\end{lemma}

\begin{proof}
Let $H$ count hooks divisible by $d$. For $d\mid N$ we have
$\ord_z F=N/d-H$, since every $[b]$ with $d\mid b$ has a simple
zero at $z$. By \cite[Corollary~5.3]{Swa}, $H=N/d$ precisely for
an empty $d$-core.

For the second assertion, the hook-content formula \cite{MPP1} gives
\[
 q^{\sum_i(i-1)\lambda_i}G_r(q)=s_\lambda(1,q,\ldots,q^{r-1}).
\]
When $d\mid r$, the root-of-unity specialization
\cite[Theorem~4.3]{RSW} vanishes unless the $d$-core is empty.
For empty core its value is, up to sign,
$\prod_{j=0}^{d-1}s_{\lambda^{(j)}}(1^{r/d})$,
where the $\lambda^{(j)}$ form the $d$-quotient.
To check nonvanishing, pad $\lambda$ with zeros to length $r$.
On the abacus with beads at $\lambda_i+r-i$, an empty core means
that every runner has $r/d$ beads \cite{LO}. Each quotient partition therefore has at
most $r/d$ parts, so every Schur factor is positive. The monomial
on the left is nonzero at $z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
The inner cell moves along the main diagonal. Each successive move
is allowed as long as the next diagonal cell exists, since the two
adjacent cells then also exist and are vacant.
All diagonal cells have content zero. Hence
\[
 S_\lambda=\sum_{(i,i)\in\lambda}[h(i,i)],\qquad
 f_X=\frac{F S_\lambda}{[N]},\qquad
 g_{X,r}=\frac{G_r S_\lambda}{[r]} .
\]
For a primitive $d$th root $z$ with $d>1$,
\[
 (1-z)S_\lambda(z)=\sum_{(i,i)\in\lambda}(1-z^{h(i,i)}).
\]
Every summand on the right has nonnegative real part, which is zero
only when the summand vanishes. Thus $S_\lambda(z)=0$ precisely when
$d\mid\delta$.

The straight factors are polynomials, and $[N]$ and $[r]$ are squarefree.
Hence all finite poles are simple. Lemma~\ref{lem:core} now gives
the first formula in \eqref{eq:den} and the same product with $d\mid r$
in place of $d\mid N$ for the second. An empty $d$-core implies
$d\mid N$ by rim hook removal. This proves the gcd formula.

If $\Phi_d$ occurs, some prime power $e$ dividing $d$ does not divide
$\delta$. Use a multiple of $d$ beads, at least $\ell(\lambda)$.
The empty $d$-core gives equal bead counts modulo $d$. Grouping
residue classes gives equal counts modulo $e$. Thus the $e$-core is empty, so $\Phi_e$
occurs in the same denominator.
\end{proof}

Billey and Swanson \cite{BS} show that every nonconstant product
of cyclotomic polynomials of orders greater than one with nonnegative
coefficients has a prime-power factor. Here we have made no assumption
on the coefficients of the denominator. Moreover, each order $d$ in
\eqref{eq:den} has a prime-power divisor among the orders that occur.

The hypothesis on the entire denominator in Corollary~\ref{cor:min}
is essential. Take $\lambda=(6,6)$, $\mu=(1)$ and $r=6$. The diagonal hooks
are $7,5$. With six beads the positions $11,10,3,2,1,0$ cover
all residues modulo $6$. With four beads the positions $9,8,1,0$
are not uniformly distributed modulo $4$.
This excludes both $4$ and $12$ in \eqref{eq:den}. Both denominators
are $[6]=\Phi_2\Phi_3\Phi_6$.

\section{Leading terms at \texorpdfstring{$q=-1$}{q = -1}}

For a single product of $q$-integers the multiplicity of $\Phi_d$,
$d>1$, counts the indices divisible by $d$ \cite{BS}.
Stanley \cite{S} used even hooks to evaluate the major index
polynomial of a naturally labelled hook length poset at $-1$.
In \eqref{eq:RI}, several terms can have the same least order, so we also need their leading coefficients.

For $D\in\E$, let $e_D$ count the cells of $\lambda\setminus D$
with even hook length. Put
\[
 M=\max_{D\in\E}e_D,\qquad
 k_I=\#\{b\in I:2\mid b\},\qquad
 L_I=\prod_{\substack{b\in I\\2\mid b}}\frac b2 .
\]
\begin{theorem}\label{thm:order}
At $q=-1$, $R_I$ has order $k_I-M$ and leading Laurent coefficient
\begin{equation}\label{eq:lead}
 \lim_{q\to-1}(1+q)^{M-k_I}R_I
  = L_I\sum_{\substack{D\in\E\\e_D=M}}\ 
      \prod_{\substack{u\in\lambda\setminus D\\2\mid h(u)}}
      \frac{2}{h(u)}>0.
\end{equation}
\end{theorem}
For $f_X$ we have $k_{I_f}=\lfloor n/2\rfloor$ and $L_{I_f}=k_{I_f}!$.
In particular, $f_X$ has a pole at $-1$ precisely when some complement
contains more than $\lfloor n/2\rfloor$ even hooks.

For the particular numerator and denominator in \eqref{eq:RI},
the same calculation gives a positive representation with
no common zero at $-1$.

\begin{theorem}\label{thm:positive}
Let $(1+q)^m$ be the largest power of $1+q$ dividing both $A_I$ and $B$.
Then $A_0=A_I/(1+q)^m$ and $B_0=B/(1+q)^m$ belong to $\NN[q]$.
Both $A_0(-1)$ and $B_0(-1)$ are nonnegative, and at least one is positive.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:order} and~\ref{thm:positive}]
We factor out the powers of $1+q$ to see why the terms of least
order cannot cancel. Put $T_b=[b]$ for odd $b$ and
\[
 T_{2j}=\frac{[2j]}{1+q}=1+q^2+\cdots+q^{2j-2}.
\]
Every $T_b$ belongs to $\NN[q]$, with $T_b(-1)=1$ for odd $b$
and $T_{2j}(-1)=j$. Define
\[
 C=\prod_{u\in\lambda}T_{h(u)},\qquad
 C_D=\prod_{b\in I}T_b\prod_{u\in D}T_{h(u)}.
\]
Let $s$ count the even hooks in $\lambda$. Since $D$ contains
$s-e_D$ such hooks, \eqref{eq:RI} gives
\begin{equation}\label{eq:extract}
 B=(1+q)^s C,\qquad
 A_I=(1+q)^{s+k_I-M}\sum_{D\in\E}(1+q)^{M-e_D}C_D.
\end{equation}
Here $M\leq s$ and the sum belongs to $\NN[q]$. Its value at $-1$
is $\sum_{e_D=M}C_D(-1)>0$, since the finite set $\E$ contains $\mu$
and each $C_D(-1)$ is positive. Also $C(-1)>0$. Thus
\[
 \ord_{-1}B=s,\qquad \ord_{-1}A_I=s+k_I-M.
\]
It follows that $m=\min\{s,s+k_I-M\}$. Cancelling $(1+q)^m$ in
\eqref{eq:extract} leaves polynomials with nonnegative integer
coefficients and nonnegative values at $-1$, at least one of which
is positive.

Subtracting the two orders gives $\ord_{-1}R_I=k_I-M$. By
\eqref{eq:extract}, only the terms with $e_D=M$ contribute to the
limit in \eqref{eq:lead}. Each contributes
\[
 \frac{C_D(-1)}{C(-1)}
 =\frac{\prod_{b\in I}T_b(-1)}
        {\prod_{u\in\lambda\setminus D}T_{h(u)}(-1)}
 =L_I\prod_{\substack{u\in\lambda\setminus D\\2\mid h(u)}}\frac{2}{h(u)}.
\]
This proves \eqref{eq:lead}, including the case $\lambda=\mu$,
when the only excited diagram is $\lambda$ and $R_I=W_I$.
\end{proof}

\begin{corollary}[Signs in lowest terms]\label{cor:sign}
Write $R_I=U/V$ in lowest terms over $\Q[q]$ with $V$ monic.
Then $U,V\in\Z[q]$ and $U(-1),V(-1)\geq0$.
\end{corollary}

\begin{proof}
Let $G$ be the monic greatest common divisor of $A_0$ and $B_0$ in
$\Q[q]$. Since $B_0$ is monic and integral, Gauss's lemma gives
$G\in\Z[q]$. Monic division gives $U=A_0/G,V=B_0/G\in\Z[q]$.
The only possible real root of $[b]$ is $-1$, since $(q-1)[b]=q^b-1$
and $[b]$ takes the value $b$ at $1$. Hence any real root of $G$
would be $-1$. Theorem~\ref{thm:positive} excludes this common root.
Being monic with no real roots, $G$ is positive on $\mathbb R$.
Division by $G(-1)$ preserves both signs.
\end{proof}

Take $p=3$ and $6\mid a$ in Theorem~\ref{thm:family}, and put $b=a/2$.
In the order shown in Section~\ref{sec:two}, the complements have $b+1,b+2,b+2$ even hooks, respectively.
Thus $M=b+2=k_{I_f}$. The product of the halves of all even hooks is
$6(b+1)!/(b-2)$, and the last two diagrams remove even hooks of
lengths $a+2$ and $4$, respectively. Hence \eqref{eq:lead} gives
\[
 f_{X_{3,a}}(-1)=\frac{(b+2)!\big((b+1)+2\big)}{6(b+1)!/(b-2)}
             =\frac{(b+2)(b-2)(b+3)}6,\qquad
 g_{X_{3,a},5}(-1)=4 f_{X_{3,a}}(-1).
\]

\subsection*{A path determinant}
We specialize the weighted path determinant of Morales, Pak and Panova
\cite[Section~3.3]{MPP2} to compute the sum in \eqref{eq:lead}.
For connected $X$, the Kreiman decomposition \cite{K} is the unique
family of disjoint north and east paths covering $X$, each starting at
the bottom of a column of $\lambda$ and ending at the right end of a
row of $\lambda$. Let $A_i,B_i$ be the start and end of the $i$th path.
Give cell $u$ weight $2t/h(u)$ if $h(u)$ is even and $1$ otherwise.
Let $K_{ij}$ be the sum of the weights of all north and east paths in
$\lambda$ from $A_i$ to $B_j$. The weight of a path is the product of
its cell weights, counting each cell once, including the endpoints. Then
\[
 \det K=\sum_{D\in\E}t^{e_D}
         \prod_{\substack{u\in\lambda\setminus D\\2\mid h(u)}}\frac2{h(u)} .
\]
Indeed, the weighted Lindstr\"om--Gessel--Viennot formula gives a
signed sum over vertex-disjoint families. To see that only the identity
matching occurs, scan the diagonals in order of increasing content.
Each step increases the content by one. Paths continuing across
two consecutive diagonals retain their northwest-to-southeast order,
since their row indices change by zero or minus one and a tie would
give an intersection. Each start and each end is the southeasternmost
cell of its diagonal. A new path therefore enters last, and an
ending path must be last in the current order. A common start and end
force a one-cell path. This determines the matching uniquely, so it
agrees with the Kreiman decomposition.

By \cite{MPP2}, the supports of these families are precisely the
complements of excited diagrams, each occurring once.
All coefficients contributed by these families are positive. Hence
\[
 \ord_{-1}R_I=k_I-\deg_t\det K,\qquad
 \lim_{q\to-1}(1+q)^{M-k_I}R_I=L_I[t^M]\det K .
\]
For example, take $W=(4,3,3)/(2)$, with starts $(3,1),(3,2)$
and ends $(1,4),(3,3)$ in this order. Summing the path weights gives
\[
 K=\begin{pmatrix}
   4t^3/3+3t^2/4 & t\\
   t^3+t^2/2 & t
 \end{pmatrix},
 \qquad
 \det K=\frac{t^4}{3}+\frac{t^3}{4}.
\]
Thus $M=4=k_{I_f}$ and $f_W(-1)=4!/3=8$.

\section{Polynomiality of the two formulas}\label{sec:examples}

Kirillov and Scrimshaw \cite[p.~5]{KS} state that $g_{X,r}$ can fail
to be a polynomial even when $f_X\in\NN[q]$. The displayed quotient
preceding their Conjecture~\ref{conj:f} is correct, but the example
does not meet the hypothesis on $f_X$.

Indeed, take $X=(3,3,2,2)/(2,1)$ and $r=4$. In the shape
$(5,5,3)/(3,2,1)$ of \cite[Example~3.5]{KS}, the bottom cell of the
inner first column cannot move, so those above it are blocked as well.
Deleting this column gives $(4,4,2)/(2,1)$, whose transpose is $X$.
Both operations preserve the excited moves on the remaining cells
and the hook lengths of their complements. Thus \cite[(3.3)]{KS}
gives the first equality below. The shifted contents
$1,2,2,3,4,5,6$ and \eqref{eq:transfer} give the second.
\[
 f_X=\frac{[7]P_X}{[2][5]},\qquad g_{X,4}=\frac{P_X}{[5]},\qquad
 P_X=(1+q^2+q^4)([5]+1)([5]+[2])+[4].
\]
Equivalently, sum the five removed hook products. The cells $(1,2)$ and $(2,1)$ can move independently.
The cell $(1,1)$ can move only after both have moved. The four diagrams retaining
$(1,1)$ contribute $[6]([5]+1)([5]+[2])$ and the last contributes
$[4][2]$. At a primitive fifth root $w$, $P_X(w)=1-w^4\ne0$,
so $g_{X,4}$ has a pole. Since $P_X(-1)=6$, $f_X$ has a simple pole at $-1$.

For a connected example, take $W=(4,3,3)/(2)$ and $r=3$.
The removed hook pairs are $(6,5),(6,2),(3,2)$, as in Jiradilok's
calculation \cite{J}. Thus
\[
 [6]([5]+[2])+[3][2]=[2][3]R,\qquad
 R=\Phi_6([5]+[2])+1=3+q^2+2q^3+q^4+q^6 .
\]
The outer hook product is $[6][5][4]^2[3]^2[2]^2$.
The shifted contents are $5,6,2,3,4,1,2,3$, so
\[
 f_W=[7](1+q^4)R\in\NN[q],\qquad
 g_{W,3}=\frac{[3]R}{1+q^2}.
\]
Since $R(i)=2-2i$ and $[3](i)=i$, the latter function has a pole at $i$.

For the converse, return to the connected shape $Z=(2,2)/(1)$
in the introduction. Its shifted contents for $r=3$ are $2,3,4$.
By \eqref{eq:transfer},
\[
 f_Z=\frac{[3]+1}{[2]},\qquad
 g_{Z,3}=[4]f_Z=(1+q^2)([3]+1).
\]
Thus $f_Z$ has a simple pole at $-1$ and $g_{Z,3}\in\NN[q]$.

\end{document}